\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[One split and spatial rigidity]{A two-block volume bound and exclusion of a single corner on a maximizing spatial path}
\begin{abstract}
We extend the helix rigidity argument for spatial hull
volume to maximizing paths on the hull boundary whose
planar facets all contain the endpoint chord. A consequence
is that a nonhelical maximizer has at least two distinct
interior tangent jumps. We control a rooted triangulation
with one large split by optimizing one of the two
resulting blocks against the state supplied by the
other. The argument uses total variation of a signed
volume functional with nonzero initial data.
\end{abstract}
\maketitle

\section{Statement}
In the unit-length spatial path problem of \cite{K}
write $W$ for sixfold hull volume and $M$ for its
unrestricted maximum. Let $B=1/(3\sqrt3\pi)$ be the
value of $W$ on the one-turn helix with pitch angle
$\arcsin(1/\sqrt3)$. We use arclength throughout.
By \cite{H} every maximizer has a unit tangent of
bounded variation. Call a point of the open parameter
interval a corner if its two one-sided tangents differ.

\begin{theorem}\label{main}
Suppose a maximizing path lies on its hull boundary
and every two-dimensional face of the hull contains
both path endpoints. Then the path is the reference
helix up to isometry and reversal.
\end{theorem}
\begin{corollary}\label{corner}
Any nonhelical maximizing path has at least two corners.
\end{corollary}
\begin{proof}
Every component of the path in the interior of the
hull is straight by chord replacement, and no terminal
interval is straight by \cite{E}. Both ends of such a
component must be corners: at a continuous tangent the
supporting plane there would contain the straight
interval. If at most one corner occurs, the path
therefore lies on the boundary. Each planar facet has
exactly three contact labels by \cite{H}, and every
interior label among them is a corner by the pressure
atom argument of \cite{Smooth}. Thus any facet must
contain both endpoints. Apply Theorem~\ref{main}.
\end{proof}

\section{One block against an external state}
For a path from zero let $D$ be its displacement and
$Y=\int x\times dx$ its area vector. Put $H=D\cdot Y$.
For a polygon these quantities are the step sum,
the sum of increasing cross products and the sum of
increasing triple determinants. Write $V(t,z,w)$
for the largest absolute terminal scalar from state
$(z,w)$ in time $t$ at speed at most one, less
$|z\cdot w|$. The terminal scalar for a continuation
of data $(D,Y)$ is
\[
               z\cdot w+w\cdot D+z\cdot Y+H .
\]
From the drift inequality in \cite[Section 4]{Swept}
we use
\begin{equation}\label{drift}
 \int_0^t |(w+z\times x+y)\cdot x'|\,ds\le V(t,z,w),
 \qquad y=\int_0^s x\times dx ,
\end{equation}
for a unit-speed continuation starting at zero.
Indeed the proof there is local in the state and
remaining time and integrating gives \eqref{drift}
for any initial data. For a state realized by a
prefix of length at most $1-t$ the terminal bound
gives
\begin{equation}\label{prefix}
                        |z\cdot w|+V(t,z,w)\le B .
\end{equation}

Consider a polygonal block with a removal order,
each step removed from the left or right end. Give
an increasing triple of physical steps the sign of
the first removed among the three, right positive.
Write $F$ for the resulting determinant sum, $D,Y$
for the physical data, and $x$ for the path in removal
order multiplying each removed vector by its side
sign $\sigma$. Thus its velocity on a step is the
physical velocity times $\sigma$. Then
\begin{align*}
 D&=\int\sigma\,dx,\qquad Y=-\int\sigma\,x\times dx,\\
 F&=-\int\sigma\, y\cdot dx .
\end{align*}
The first identity is immediate. For a pair in removal
order the permutation sign is minus the first side
sign, leaving minus the second sign after reorientation.
For a triple the formula follows as in \cite{Smooth},
or directly: moving the first removed from the right
end to the front crosses two positions, and the order
of the remaining pair has sign minus the second side
sign. Multiplying the triple sign and the three
reorientations leaves minus the last side sign.
In particular a block of length $t$ satisfies
\begin{equation}\label{support}
               |F+Y\cdot z-D\cdot w|\le V(t,z,w)
\end{equation}
by \eqref{drift}.

\begin{lemma}\label{replace}
For fixed $z,w,t$, either sign of the right side in
\eqref{support} can be approached as a value of the
expression inside the absolute value by blocks of
length $t$ removing always from the same end. For
these blocks $|F|=|H|$.
\end{lemma}
\begin{proof}
Choose a continuation maximizing the absolute terminal
scalar, available by compactness as in \cite{Swept}.
It may be approximated by polygonal paths of length
exactly $t$, using inscribed chords and adding an
out-and-back pair for any slack. This pair changes
neither displacement nor area. For these continuations
the absolute scalar change has lower limit at least
$V(t,z,w)$ by the reverse triangle inequality, and
is at most $V(t,z,w)$ by \eqref{drift}. Use each
continuation as the path $x$ in the removal identity,
with either constant side sign, taking physical vectors
in reverse order for right removal and negating them
in forward order for left removal. The expression is
minus the chosen sign times the scalar change.
\end{proof}

\section{Joining two blocks}
For two such blocks $A,C$ of total length one put
\[
       J=F_A+F_C+Y_A\cdot D_C-D_A\cdot Y_C .
\]
\begin{theorem}\label{two}
One has $|J|\le B$. If along a sequence $|J|\to B$
and both lengths have positive limits, then each
block separately, in any uniform limit of the
arclength paths, is a subarc of a unit-length
reference helix up to isometry and traversal reversal.
\end{theorem}
\begin{proof}
Hold $A$ fixed. The terms involving $C$ are precisely
the expression of \eqref{support} for $(-D_A,-Y_A)$.
Replace $C$ by a constant-side block $C'$ using
Lemma~\ref{replace}, choosing the sign to reinforce
$F_A$. This gives $|J|\le |J'|+\epsilon$ with
arbitrarily small $\epsilon>0$. Next hold $C'$ fixed
and apply \eqref{support} to $A$. With $t$ the length
of $A$,
\[
       |J'|\le |D_{C'}\cdot Y_{C'}|
                    +V(t,D_{C'},Y_{C'})\le B .
\]
This proves the bound. The symmetric argument first
replaces $A$ by $A'$ and uses the prefix state
$(-D_{A'},-Y_{A'})$, realized by reversing step
order and negating every step.

For the limit claim take $\epsilon\to0$ and concatenate
the physical prefix $C'$ with the removal path of $A$.
The total variation of its signed scalar is at least
$|J'|$: the prefix contributes at least its terminal
magnitude and the remaining variation dominates the
absolute signed integral in \eqref{support}.
Thus the compactness lemma of \cite[Section 5]{Smooth}
gives, along a subsequence, uniform convergence to
a unit-speed helix and strong $L^2$ convergence of
velocities. The signed integral on the second part
must exhaust its variation up to $o(1)$ since the
total variation is bounded by $B$. The limiting scalar
derivative is continuous and of strict constant sign
in the open unit interval by the tangent triple
formula on the helix. It follows that the minority
side of removal occupies length tending to zero:
on any compact interior interval the derivative has
absolute value bounded below and the densities converge
in $L^1$. Deleting those steps changes images by
vanishing distance, and the other steps recover the
physical block in forward order with signs reversed
or in reverse order, exactly as in \cite{Smooth}.
Thus the limiting block image is a helical subarc.
The limit traversal has speed at most one and duration
equal to the arc length, forcing ordinary arclength
order up to reversal. Replacing $A$ first proves the
claim for $C$.
\end{proof}

\section{Facets through the chord}
We now prove Theorem~\ref{main}. Use the ordered hull
samples of \cite[Section 3]{Smooth}. We explain the
modifications for possible facets. All path labels are
extreme by the boundary contact lemma there and the
path is injective by \cite{H}. Its endpoint chord
lies on the boundary by \cite{E}. It is a face of
dimension one: in a supporting plane containing it,
either the face is already a segment or it is a
triangle with the two ends as vertices. In either
case any convex representation of the midpoint by
path points uses only the ends. In fact a supporting
line of the triangle in its plane through the edge
suffices in the second case.

The approximating paths with exposed successive steps
converge uniformly in normalized arclength and their
lengths converge to one, using only the boundary
approximation in \cite{Smooth}. On the sampled hull
boundary choose points tending to the chord midpoint
by radial projection and triangulate. In a triangle
containing such a point two vertices must approach
the two different path endpoints along a subsequence,
by passing to limits of barycentric representations.
Trim to those labels, discarding vanishing length.
The joining side lies in a supporting plane and can
be retained as an edge of a boundary triangulation:
even if it is a diagonal, triangulate the remaining
convex face containing it with that diagonal.
The exposed successive edges persist. Normalize total
length to one.

As in \cite[Section 4]{Smooth}, the two disks bounded
by the resulting cycle have rooted triangulations
$T_1,T_2$ with
\[
                         W=\tfrac12|F_{T_1}-F_{T_2}|.
\]
Here a triangle at the root divides the open list
into two consecutive children, and each child is
divided recursively. $F_T$ is the increasing triple
determinant sum with sign positive if the first
separating split puts two steps on the left and
negative otherwise. At any split the recursion is
exactly the expression $J$ above, with the two child
functionals in place of $F_A,F_C$.

For each disk choose a split maximizing the smaller
child length and pass to limiting lengths and labels.
If the smaller length tends to zero, then $F_T$ is
within $o(1)$ of a single removal functional. Indeed
follow larger children, removing the smaller sibling
as a block from its side until only a single step
remains. The sign formula is exact for triples in
distinct removed blocks. The other triples cost at
most twice the sum of squared block lengths, tending
to zero. Hence $|F_T|\le B+o(1)$ with equality in
the limit forcing the whole path to be a helix by
\cite[Sections 5 and 6]{Smooth}.

Otherwise the maximizing split triangle limits to
three distinct contact labels in a supporting plane.
They cannot be collinear by extremality. The limiting
facet therefore contains the two endpoints by
hypothesis, and has exactly three labels by \cite{H}.
Thus the limiting times are $0,s,1$ with $0<s<1$.
Steps outside this parent interval have length sum
$o(1)$, and triples involving them have total absolute
contribution $o(1)$. Within each child the maximum
smaller length tends to zero: a further split with
positive limiting smaller length would give a facet
missing one endpoint. The same removal argument on
each child now applies. Scaling their joint length
to one costs $o(1)$ in the determinant sum. By
Theorem~\ref{two}, $|F_T|\le B+o(1)$, and equality
in the limit forces smooth helical subarcs on both
sides of $s$.

Since $M\ge B$, both disks must attain their bounds
in the limit. If either has no positive limiting
split the proof is finished. If both have such splits,
the two limiting middle labels must differ. Otherwise
the two triangles converge to the same nondegenerate
triangle with opposite outward orientations because
the two disk orientations are opposite in increasing
order. This would put the full-dimensional limiting
hull in a plane. But each of the two distinct middle
labels must be a corner by the facet pressure argument.
Each is interior to a smooth block given by the other
disk, a contradiction. This completes the proof.

\texttt{Item20OneSplit.lean} checks the block sign
and scalar comparison inequalities. The continuation,
limit and triangulation arguments are written proofs.


\begin{thebibliography}{9}
\bibitem{H} P. Gaur, Strict increase of height along every
spatial convex hull volume maximizing path, Paper 088 (2026).
\bibitem{E} P. Gaur, The endpoint chord of a spatial hull
volume maximizing path lies on the hull boundary, Paper 089 (2026).
\bibitem{Swept} P. Gaur, Sharp total variation of the signed
volume of initial spatial subarcs, Paper 098 (2026).
\bibitem{Smooth} P. Gaur, Every continuously differentiable
unit-speed spatial hull volume maximizer is a one-turn
helix, Paper 099 (2026).
\bibitem{K}  Polyominoes with maximum convex hull:
a diploma thesis and beyond, \href{https://arxiv.org/abs/2612.18485}{arXiv:2612.18485} (2026).
\end{thebibliography}
\end{document}